\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\conv}{\operatorname{conv}}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\newcommand{\D}{\mathcal D}
\newcommand{\abs}[1]{\left|#1\right|}
\title[Spatial volume near the helix]{A local isoperimetric inequality for spatial\\ convex hull volume near the helix}
\begin{abstract}
We show that the one-turn helix with pitch angle
$\arcsin(1/\sqrt3)$ is a strict local maximizer of convex
hull volume for spatial curves of prescribed length in
the $C^1$ topology, modulo isometry and reparametrization.
Both ends may vary. After normalization by the endpoint
chord the deficit bounds a squared derivative distance.
The proof separates ordinary supporting lines, contacts
near the apex of a ruling and interactions near the chord.
The last contribution is bounded by the mixed area of two
concave envelopes.
\end{abstract}
\maketitle
\section{The result}
Let $T=2\pi$, $b=1/\sqrt2$ and
$P(t)=(\cos t-1,\sin t)$ on $[0,T]$. Write $\gamma_X$
for the curve $(X(t),bt)$, $L(X)$ for its length and
$V(X)$ for its hull volume. Let $J$ be positive planar
quarter turn. Use subscript zero for the reference $X=P$.
Then $6V_0=bT^2$, $L_0=T\sqrt{3/2}$.

\begin{theorem}\label{main}
For some $c,\delta>0$, if $X=P+f$ with $f(0)=f(T)=0$,
$\|f\|_{C^1}<\delta$ and $\int_0^T f\cdot JP=0$, then
\[
    6V_0(L(X)/L_0)^3-6V(X)\ge c\int_0^T|f'|^2 .
\]
\end{theorem}

For any sufficiently $C^1$-close parametrized curve, align
the endpoint chord by translation, rotation and uniform
scaling, then parametrize by increasing height. A small
rotation around the chord gives the integral condition,
since its derivative at the reference curve is
$\int |P|^2>0$. These operations are continuous at the
reference in $C^1$. Thus the ratio $V/L^3$ has strict
local maximum $1/(18\sqrt3\pi)$ modulo similarities and
reparametrization. 4]{K}.

The $C^{1,1}$ result \cite{L} used absolute determinants,
whose upper bound can fail in weaker neighborhoods
\cite{O}. The endpoint projections in \cite{C} treat $C^1$
changes supported inside a fixed interior interval. Simply
taking the entire cone from each endpoint may amplify a
very short perturbation near its apex. We use the actual
support inequalities there, and a different pair of graphs
near the chord.

\section{The comparison to prove}
Conduct the volume calculation in coordinates $(x,y,h)$
with physical height $bh$. Write
\[
  S(X)=T\int_0^T\det(X,X')\,dt,\qquad
  \mathcal V(X)=6V(X)/b .
\]
Use the oriented frame $U=P'$, $W=P''$ and for $Z'=uU+vW$
write
\[
  A(Z)=\int_0^T(v^2+u^2/3),\quad
  Q(Z)=A(Z)-\int_0^T\det(Z,Z')
                  +\frac4{3T}\left(\int_0^T u\right)^2 .
\]
Suppose a sequence $f_j\to0$ in $C^1$ violates the
conclusion with $c=1/j$. Set $\eta=\|f_j'\|_2>0$,
$F_j=f_j/\eta$ and $X=P+f_j$. After extraction $F_j$
converges uniformly and weakly in $H^1$ to $F$ vanishing
at both endpoints. We also take a weak limit $\nu$ of
the probability measures $|F_j'|^2\,dt$ on $[0,T]$.

As in \cite{C}, the Taylor expansion of the speed at
$\sqrt{3/2}$ gives
\[
 T^2(L(X)/L_0)^3-S(X)=T\eta^2 Q(F_j)+o(\eta^2).
\]
Indeed for $f_j'=uU+vW$ the speed change is
$(u+(v^2+u^2/3)/2)/\sqrt{3/2}+O(|f_j'|^3)$ and the
linear change of $S$ is $2T\int u$ by integration by parts.
For $Z=xU+yW$ with zero endpoints, $u=x'-y$ and
$v=y'+x$. Integration of $(xy)'$ gives
\[
   Q(Z)=\int_0^T(y'^2-y^2+u^2/3)
                       +\frac4{3T}\left(\int_0^T y\right)^2 .
\]
The periodic Wirtinger inequality gives $Q\ge0$. Equality
requires $u=0$ and $y$ a first harmonic with zero mean.
Thus $y=a\sin t$ by the endpoint values, and
$x=a(1-\cos t)$, so $Z=aJP$. Our rotation condition removes
this possibility except at zero.

It therefore suffices to show
\begin{equation}\label{goal}
   \limsup_j\left\{\frac{\mathcal V(X)-S(X)}{T\eta^2}
                      -\frac34 A(F_j-F)\right\}\le0.
\end{equation}
Indeed $Q(F_j)=Q(F)+A(F_j-F)+o(1)$ by the convergences.
A violating sequence would force $Q(F)=0$ and
$A(F_j-F)\to0$, hence $F=0$ and $\|F_j'\|_2\to0$,
a contradiction.

\section{Reference surfaces and error convention}
Fix small $\sigma>0$ and a smooth planar field $G$ supported
in $(0,T)$ with $\|G'\|_2\le2$. Use
\[
         R=P+\eta G,\qquad g=X-R=\eta(F_j-G).
\]
Write $\zeta=\|g\|_\infty$, so $\|g'\|_2\le3\eta$ and
$\|g\|_{C^1}\to0$. We first let $j\to\infty$ for fixed
$\sigma,G$, then approximate $F$ by $G$ in $H^1_0$, then
let $\sigma\downarrow0$. For fixed $\sigma$ the term
\begin{equation}\label{err}
      O_\sigma(\zeta^2+\eta\zeta)+o_{\sigma,G}(\eta^2)
\end{equation}
is negligible in these limits after division by $\eta^2$,
because $\zeta/\eta\to\|F-G\|_\infty$. All constants with
subscript $\sigma$ alone are independent of $G$ for
sufficiently large $j$ since $R\to P$ smoothly.
We use the uncentered interval maximal function $M$ of
$|g'|$, with $\|M\|_2\le C\eta$ by the Hardy--Littlewood
maximal inequality. In particular
$|g(s)-g(t)|\le M(t)|s-t|$.

Put $r(t)=(R(t),t)$ in the height coordinates. The reference
hull has two surfaces
\[
 Y=e+\lambda(r(t)-e),\qquad 0<\lambda<1,\quad 0<t<T,
 \qquad e=(0,0,0)\text{ or }(0,0,T).
\]
Write $n_e(t)$ for the outward cross product of $r(t)-e$
and $r'(t)$ in the appropriate order, $N=n_e/|n_e|$.
The area element is $dA=\lambda|n_e|\,d\lambda\,dt$.
Indeed the planar traces $R(t)/\ell(t)$, for
$\ell=t,T-t$ respectively, close by vertical segments
to convex regions as in \cite{C}. The reference determinant
of first and second derivatives there is
$(\ell-\ell'\sin t)/\ell^3>0$ for $P$, and the perturbation
is smooth and fixed away from the ends. The angle of $R$
is strictly increasing. In each direction the two cones
are attained up to their meeting point on the curve by
the corresponding rulings. In particular $\mathcal V(R)=S(R)$.

Choose a fixed interior point $O=(-c_0,0,T/2)$ with
$c_0>0$ small. The reference support distances
$N\cdot(Y-O)$ are bounded below uniformly. On the ray
from $O$ through $Y$ write $Y+\rho(Y-O)$ for the actual
radial boundary point. The Hausdorff bound $\zeta$ and
an inscribed ball give $\rho=O(\zeta)$ by dilation.
Set $d_Y=\rho N\cdot(Y-O)$. Radial integration gives
\begin{equation}\label{rad}
 \mathcal V(X)-S(X)
 =6\int_{\partial\conv r}
       \left(d_Y-\lambda N\cdot(g(t),0)\right)dA
            +O(\zeta^2+\eta\zeta).
\end{equation}
Indeed the radial Jacobian for the displacement parameter
is $(1+\rho)^2N\cdot(Y-O)$. The subtracted integral
including its factor six equals $S'(R)g$, by adding
$n_0+n_T=-(0,0,T)\times r'$ and integrating in $\lambda$.
The remaining quadratic term in $S$ is $O(\zeta\eta)$.

\section{Near a ruling apex}
Take the lower apex and $0<t<\sigma$. Constants in this
section are absolute. For a fixed small $s_0>0$ and all
sufficiently small $\sigma$,
\[
   N\cdot r(s)\le-c s(s-t)^2\quad (0\le s\le s_0),
   \qquad N\cdot r(s)\le-c'\quad(s_0\le s\le T)
\]
for positive $c,c'$. In fact $R(s)/s$ extends smoothly
to zero. For $P$ its derivative there is $(-1/2,0)$ and
second derivative $(0,-1/3)$. Its supporting tangent
therefore has uniform quadratic separation on the short
arc, by Taylor expansion, also for $R$. Multiplication
by $s$ restores the spatial inequality, with the horizontal
normal component bounded away from zero. On the remaining
compact interval the limiting inequality is strict by
$\sin s<s$. Also $|n_0(t)|=O(t^2)$.

Tilt $N$ by adding vertical component
$-N\cdot(g(t),0)/t$, of magnitude $o(1)$. The resulting
functional vanishes on the perturbed ruling. Its maximum
on the whole perturbed hull is at most
\[
                 C\big(\eta^2/t^2+M(t)^2/t\big).
\]
Indeed for $s<t/2$ the error is at most
$|g(s)|+s|g(t)|/t\le6\eta\sqrt s$, against a loss
at least $cs t^2/4$. For $t/2\le s\le s_0$ subtract
the value at $t$. The error is at most
$2M(t)|s-t|$, against $ct(s-t)^2/2$. Complete the
square in either case. The rest stays strictly negative.

At $Y$ this functional has value $-\lambda N\cdot(g(t),0)$.
Its value on $Y-O$ is within $C|g(t)|/t$ of the positive
reference support distance. Dividing the radial inequality
thus bounds the integrand in \eqref{rad} above by
\[
         C\big(\eta^2/t^2+M(t)^2/t+|g(t)|^2/t\big).
\]
Integration with the area weight $O(t^2)$ costs
$O(\sigma\eta^2)$. Reversing height and reflecting the
second coordinate handles the other apex.

\section{Changing the comparison surface on a ray}
For the rest of either surface $\ell(t)\ge\sigma$.
We use the point on the \emph{perturbed ruling surface}
on the same ray, whether or not this is a hull point.
Denote it by
\[
  Y^*=Y+\rho_*(Y-O)
      =e+\lambda_*\big((X(t_*),t_*)-e\big).
\]
Allow $\lambda_*>1$. Near the end opposite the apex extend
the parameter slightly beyond the interval if necessary
by a $C^1$ extension of the perturbation using endpoint
derivatives. In fact $t_*$ stays inside as shown below.

Set $\rho_*=\lambda z$ and $\lambda_*=\lambda(1+l)$.
After division by $\lambda$ the equation has unknowns
$z,l,t_*-t$ and leading columns $Y-O$, $-(r(t)-e)$,
$-r'(t)$. The determinant has magnitude
$|n_e|N\cdot(Y-O)$, bounded below on this compact range
including $\lambda=0$. The inverse function theorem gives
a unique nearby solution with
\[
                 |z|+|l|+|t_*-t|\le C_\sigma |g(t)|.
\]
For uniformity, on a fixed small ball the derivative differs
from the leading matrix by an arbitrarily small amount
by smooth convergence of $R$ and $C^1$ smallness of $g$.
The contraction obtained by multiplying the residual by the
inverse leading matrix has initial displacement bounded by
$C_\sigma|g(t)|$. Since $g$ vanishes at the ends with
$\|g'\|_\infty=o(1)$, no extension is ultimately needed.
Also the parameter maps tend to identity in $C^1$ by
implicit differentiation.

Dotting the equation with $N$ now gives
\[
 \rho_* N\cdot(Y-O)=\lambda N\cdot(g(t),0)
       +O_\sigma\big(\lambda(|g(t)|^2+M(t)|g(t)|)\big).
\]
Thus up to \eqref{err} we need only bound
$6\int(\rho-\rho_*)_+ N\cdot(Y-O)\,dA$.
The change $(\lambda,t)\mapsto(\lambda_*,t_*)$ is
injective on the surface rectangle by $C^1$ closeness
to identity. Its Jacobian is $1+o(1)$ and
$\lambda_*/\lambda=1+o(1)$. This also shows that area
on the perturbed surface pulls back to $(1+o(1))dA$.

\section{Ordinary contacts}
For $\sigma\le t\le T-\sigma$ we use the graph argument
of \cite{C}. We give the details needed for localization.
Consider the projection $q=R/\ell$ and the perturbed
trace $X/\ell$. On a short chart in the middle range the
latter is a graph in oriented tangent coordinates, lying
above its lower convex envelope. Use the supporting line
of that envelope at the horizontal coordinate of $t_*$.
It lifts to a supporting inequality for the entire actual
hull through $e$. Indeed these lines tend uniformly to
the reference tangent lines there. This follows by strict
positive curvature and uniform convergence, on any smaller
chart. All other parameters outside the chart have a
uniform strict separation for the limiting projected trace,
including the removable value at the apex. The full
projected traces converge uniformly even there since
$|g|/\ell\le\|g'\|_\infty$. Use finitely many smaller
charts with larger charts available around them.

For a planar graph gap $D$ at $t_*$ the slack at $Y^*$
in this inequality, using a horizontal normal of length
one, is at most $\lambda_*\ell(t_*) D$. The lifted
outward normal tends to $N$ divided by the length of
its horizontal component. Divide by its positive product
with $Y-O$ to bound $\rho-\rho_*$. Since the horizontal
component of $n_e$ has length $\ell^2|q'|$, changing
variables to the perturbed surface and integrating
$6\lambda_*^2$ up to $1+o(1)$ gives the upper bound
\[
             (2+o(1))\int \ell^3 |q'| D\,dt_*
\]
when charts are taken in the tangent direction of each
gap. More precisely the intervals off the contact set
have lengths uniformly tending to zero by strict convexity
of the limiting trace. Each is bounded by a supporting
chord, so we take the graph over the tangent at the left
end of this interval. The chord endpoints and gap arcs
are independent of the local coordinates as they are
consecutive contact points of the full projected hull.
This counts each gap once. Include each such interval
meeting the changed parameter range in full. For large
$j$ these intervals lie in $[\sigma/2,T-\sigma/2]$.

For clarity, if $l$ is the chord, $z$ the perturbed graph
minus $l$, and $a$ the smooth reference graph with
$a''\ge k>0$, then
\begin{equation}\label{bridge}
 k\int z\le-\int z'a'
    =\int z'((l+z)'-a')-\int(z')^2
    \le\tfrac14\int| (l+z)'-a'|^2 .
\end{equation}
The horizontal coordinate on the perturbed chart has
derivative $|q'|+o(1)$ and the lower curvature bound
may be taken as $\det(q',q'')/|q'|^3+o(1)$ uniformly
on that gap. The difference in slopes at the same
abscissa is
\[
 \frac{\det(q',g')}{\ell|q'|^2}
                 +O_\sigma(|g|)+o(1)|g'|.
\]
This follows by subtracting ratios at equal parameter,
then shifting the reference parameter by $O_\sigma(|g|)$.
Freezing the continuous factors on each shrinking interval
and using \eqref{bridge} thus bounds each surface contribution
up to \eqref{err} by
\[
 \frac12\int_{\sigma/2}^{T-\sigma/2}
          \ell\,\frac{\det(q',g')^2}{\det(q',q'')}\,dt.
\]
Here $R$ may be replaced by $P$ by smooth convergence.

Write $g'=uU+vW$, $p=t-\sin t$, $q_*=T-p$, $c=1-\cos t$.
Since $P=\sin t\,U-cW$, the sum of the two integrands
before the factor $1/2$ equals
\[
 \frac{(pv-cu)^2}{p}+\frac{(q_*v+cu)^2}{q_*}
              =T(v^2+c^2u^2/(pq_*)).
\]
Now $pq_*\ge2c^2$ since the difference vanishes at zero,
is symmetric about $\pi$ and has derivative
$c(T-2t-2\sin t)\ge0$ up to $\pi$. Thus the middle
contribution is at most
\begin{equation}\label{middle}
             \frac{3T}4\int_{\sigma/2}^{T-\sigma/2}
                                   (v^2+u^2/3)\,dt
\end{equation}
up to \eqref{err}.

\section{The chord and its two profiles}
It remains to treat the surface from the upper apex
at $0<t<\sigma$ and the surface from the lower apex at
$T-\sigma<t<T$. Use $(x,y,h)$ coordinates, with
$\alpha=1-h/T$, $\beta=h/T$. From the curve near zero
form the graph
\[
             s=\frac{X_2(t)}{1-t/T},\qquad
             A_0(s)=\frac{X_1(t)}{1-t/T}.
\]
From the other end use
$s=-X_2(t)/(t/T)$ and $A_1(s)=X_1(t)/(t/T)$.
Take both domains $[0,8\sigma]$ by local inversion, possible
since the derivatives in time measured from the respective
ends are $1+O(\sigma)+o(1)$. The corresponding reference
graphs $B_i$ from $R$ start at zero with zero derivative,
and
\[
      -B_i''=1+O(\sigma)+o(1)\ge k,
       \qquad k=1-C\sigma>0
\]
for large $j$. Use an absolute $C$ large enough.
The actual graphs converge in $C^1$ to the limiting
profiles. Let $C_i$ be their least concave majorants.

For $-\beta\,8\sigma\le y\le\alpha\,8\sigma$ put
\[
  Z(y,h)=\max_{\alpha s-\beta t=y}
             \{\alpha C_0(s)+\beta C_1(t)\},\qquad
  Z_0(y,h)=
  \begin{cases}
   \alpha A_0(y/\alpha)&y\ge0,\\
   \beta A_1(-y/\beta)&y<0 .
  \end{cases}
\]
Only $0<h<T$ is needed. The two patches of $Y^*$ lie
on $x=Z_0$. On the first patch $0\le y/\alpha\le
(1+O(\sigma)+o(1))\sigma$, and the corresponding
negative ratio obeys the same bound on the second.
Indeed $\lambda_*$ equals $\alpha$ divided by $1-t_*/T$
on the first patch. Also $h$ remains in $(0,T)$ since
$|\rho_*|\le C_\sigma\lambda |g(t)|$, with $|g(t)|$
bounded by $o(1)$ times distance to the nearer end.
The two patches have disjoint planar projections apart
from null sets and project injectively by the graph formulas.

\begin{lemma}
At each of these base points $(y,h)$ the plane
\[
  x'=p y'+(1-h'/T)M_0+(h'/T)M_1,
  \qquad
  M_i=\max_s (A_i(s)-(-1)^i p s)
\]
passes through $(Z(y,h),y,h)$ for some $|p|\le2\sigma$
and bounds the entire actual hull from above in $x'$.
\end{lemma}
\begin{proof}
Suppose $y\ge0$ and start the constrained maximum at
$s=y/\alpha,t=0$. If increasing both variables does not
help, use a supporting slope $p$ of $C_0$ there with
$-p$ supporting $C_1$ at zero. Otherwise at the maximum
use opposite supporting slopes. To justify the bounds,
the envelope slopes differ uniformly from $-s$ by
$O(\sigma^2)+o(1)$. At contacts this follows from the
derivatives, and on gaps from the chord slopes since
maximum gap length tends to zero by strict concavity.
At the endpoints take one-sided slopes, also controlled
by the same argument. Thus a maximum away from the starting
point occurs before either variable reaches $2\sigma$,
and the common slope there has magnitude at most
$O(\sigma^2)+o(1)$ since both upper slopes have this
upper bound. At the starting point the slope has magnitude
below $2\sigma$ by the patch bound. This also covers
$y=0$, and the other half follows by interchange.
A linear functional has the same maximum on the graph
and its upper concave envelope for the indicated sign,
proving equality at $Z$.

Both intercepts $M_i$ are nonnegative. On the first
curve portion $x'-py'\le(1-h'/T)M_0$ by definition
and similarly on the second. On the intervening curve
$x'-py'\le0$ for large $j$, since in the limit
$1-\cos t>2\sigma|\sin t|$ throughout the middle
interval, whose ends have distance at least $6\sigma$
from zero and $T$. This proves the bound.
\end{proof}

The plane normal with first coordinate one is within
$O(\sigma)$ of the first axis, as $M_i=O(\sigma^2)$.
So are the outward unit normals on both reference and
perturbed patches. Use the plane at the base of $Y^*$
to bound $(\rho-\rho_*)_+$, dividing the slack $Z-Z_0$
by its normal product with $Y-O$. The ratio of
$N\cdot(Y-O)$ to this denominator is $1+O(\sigma)$
by uniform transversality. Changing to perturbed surface
area and then projecting to $(y,h)$ costs another factor
$1+O(\sigma)+o(1)$. The resulting integrand is nonnegative,
so we may enlarge to the entire domain of $Z$. This bounds
the chord contribution by
\begin{equation}\label{mix}
     (1+O(\sigma)+o(1))\,6\int_0^T\int (Z-Z_0)\,dy\,dh .
\end{equation}

\section{Evaluating the mixed area}
Put $D_i=C_i-A_i$, $k_i=A_i-B_i$, $g_i=C_i-B_i$.
The exact value of the double integral in \eqref{mix},
including its factor six, is
\begin{equation}\label{area}
   2T\sum_i\int D_i+
             T\iint(C_0'(s)+C_1'(t))_+\,ds\,dt .
\end{equation}
Indeed replacing each $A_i$ in $Z_0$ by $C_i$ gives
the first term by integration of $\alpha^2,\beta^2$.
For the rest start at the point on the constraint with
one variable zero. Increasing $\alpha s$ and $\beta t$
by a common amount $z$ gives derivative $C_0'+C_1'$,
nonincreasing almost everywhere. The maximum gain is
the integral of its positive part. The Jacobian from
$s,t$ to $y,z$ is $\alpha\beta$ in absolute value on
either side. Integration in $h$ proves \eqref{area}.

By $B_i'(s)\le-ks$, the double integral of positive
parts is at most
\[
  \iint\left((g_0'(s)-kt)_++(g_1'(t)-ks)_+\right)\,ds\,dt
            \le\frac1{2k}\sum_i\int (g_i')^2 .
\]
For each profile, dropping the index, integration by parts
on the open gaps gives
\[
 \int (k_i')^2
    =\int (g_i')^2+\int (D_i')^2+2\int (-B_i'')D_i .
\]
Indeed the majorant is affine on each gap, $D_i$ vanishes
at its ends and $D_i'=0$ almost everywhere on the contact
set. Also $4k\int D_i\le\int(k_i')^2$ by
\eqref{bridge} with signs reversed. It follows that
\eqref{area} is at most
\[
                  \frac{3T}{4k}\sum_i\int(k_i')^2 .
\]
In particular the mixed term and the separate gaps cannot
simultaneously use their individual worst bounds.

At the same abscissa in the two profile graphs, subtraction
of derivatives as in Section 6 gives on the first portion
\[
     k_0'(s)=g_1^{\rm hor}{}'(t)
                 +O(\sigma)|g'(t)|+O(|g(t)|),
\]
where $g_1^{\rm hor}$ denotes the first coordinate of
the spatial perturbation's planar part $g=X-R$.
Indeed the denominator derivative $ds/dt$ is $1+O(\sigma)$,
the reference slope is $O(\sigma)$ and the change of
reference parameter is $O(|g(t)|)$. The second formula
uses reversed time. Since $W$ is within $O(\sigma)$ of
the negative first axis here, this bounds the total
in \eqref{mix} by
\[
 \frac{3T}4\int_{\min(t,T-t)\le10\sigma} v^2\,dt
       +O(\sigma\eta^2)+O_\sigma(\eta\zeta+\zeta^2)
       +o_{\sigma,G}(\eta^2).
\]

\section{Conclusion}
Add the apex, middle and chord bounds in \eqref{rad}.
The overlap of the last two estimates costs at most
$C\int_{\sigma/2\le\min(t,T-t)\le10\sigma}|g'|^2$.
Divide by $T\eta^2$, pass to the upper limit and approximate
$F$ by $G$ as above. The overlap is bounded in these limits
by a constant times the mass of the closed overlap under
$\nu+|F'|^2\,dt$. This tends to zero as $\sigma\downarrow0$,
even if $\nu$ charges the endpoints, since the overlap
excludes the endpoints. All other errors vanish by
\eqref{err} or the factor $\sigma$. This proves
\eqref{goal} and Theorem~\ref{main}.

The module \texttt{Item20FreeEnds.lean} checks the scalar
splitting, mixed term, support and deficit estimates.
The geometric and limiting arguments are outside Lean.

\end{document}